\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={An obstruction to splitting-cost bounds in Collatz trees},
 pdfauthor={Christopher D. Long},pdfkeywords={Collatz map, inverse trees, antichains, logarithmic density}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\1}{\mathbf 1}

\newcommand{\PP}{\mathbb P}

\newcommand{\purl}[2]{\href{https://github.com/plasma-ai/collatz/blob/e501190a82635e166e47e06e713026508bd8f32d/#1}{#2}}
\newcommand{\rs}[2]{\href{https://rstation.ai/problems/collatz/papers/#1}{#2}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\title{An obstruction to splitting-cost bounds\\in Collatz trees at all inverse depths}
\author{Christopher D. Long}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct arbitrarily long finite strings of successive increasing Collatz minima up to a specified terminal time for which the total stopped capacity of \emph{all} predecessors of the final site is arbitrarily small relative to the sum of logarithmic splitting costs. The proof controls competing inverse words across all the prescribed segments simultaneously, then chooses an integer lift by averaging over ordinary targets. The forward parity choices can be made consistent for all finite prefixes of one infinite word. A further result localizes excess capacity in the true infinite-time forest to vertices whose approach to the minimum is exceptionally slow. We use harmonic estimates from Note I and an ordinary-target comparison of Lean Assurance Lab. These bounds do not exclude escape.
\end{abstract}

\paragraph{Relation to prior work.}
We use Note I \cite{long} for the density estimates. The positive bridges and the killed-walk kernel in \cite[Proposition 4, (28)]{compression} precede the competing-word argument of \cite[\S5.4]{bridge}. The latter already controls every competing inverse gain up to a prescribed odd depth. Weaver \cite[\S3]{meeting} also bounds squared gains and studies unrestricted continuation with Haar-distributed ternary digits. For related integer endpoint comparisons see \cite{shield,cross}. Our construction needs a bound on the sum of first powers. It combines a moving lower bound for all competing displacements, uniformity under affine changes of the terminal class, and simultaneous control at several cuts on one positive integer path. The stopped weight is taken over the entire incoming tree. We make no priority claim for the individual bridge, the ordinary-target comparison \cite[(2)]{aggregate}, or the reciprocal packing estimate \cite[Lemma 1]{val}.

\section{What a finite string can force}

Work on the positive odd integers with $U(x)=(3x+1)2^{-v_2(3x+1)}$. A unit is an integer prime to three. Write $a=3/2$ and $\lambda=\log_2 3$. For a nonperiodic odd unit $C$, take all odd unit visitors to $C$, up to their first visit. On this tree let $m_C(v)$ be the least value from $v$ through $C$, including the endpoints. Stop each path on reaching that minimum. Let
\[
 \mathcal W(C)=\sup_{\mathcal A}\sum_{v\in\mathcal A}m_C(v)/v
\]
over finite antichains of this stopped forest. There is \emph{no} restriction on predecessor heights, exponents, or depths.

A skipped link has successive odd sites $b=x_0,x_1,\ldots,x_n=c$, $n\ge2$, $b<c$, and $x_i>c$ for $0<i<n$. For the division total $H$ and peak $M$ put
\[
 R=M/c,\quad Q=b\sum_{i=0}^{n-1}1/x_i,\quad
 q=c+1-3^n(b+1)2^{-H},\quad s_0=\log(1+q^2 R).
\]
All unmarked logs are natural. Section~\ref{sec:lift} verifies the same growth for the logarithm of the arithmetic factor obtained by splitting the shifted correction into positive integers.

\begin{theorem}\label{th:counter}
There are absolute $A_0,A_1,\epsilon>0$ and an unbounded set of integers $H$ with the following property. For each $H$ in that set and every $r\ge1$ there are arbitrarily large integer starts with $r$ consecutive skipped links ending at a nonperiodic $C$. Each link has $H$ shortcut steps and $n=\lceil H/\lambda\rceil$ odd steps. On every link
\[
 v_2(b+1)=2,\quad v_3(c+1)=0,\quad Q\le A_0,\quad
 \tfrac12\le q\le A_0,\qquad \log R,\ s_0\ge \epsilon\sqrt H .
\]
The full tree satisfies
\[
 \boxed{\mathcal W(C)\le A_0\exp(A_1r).}
\]
In particular one can let $r\to\infty$ and take $H$ so large that $\mathcal W(C)/\sum s_0\to0$.
\end{theorem}

These are genuine positive integer trajectories through $C$. The named minima are relative to that terminal time. The theorem does not say that the orbit after $C$ stays above $C$. It excludes a uniform conversion based on a finite string and its complete incoming tree with these stopping rules. A bound that uses genuine \emph{infinite} tail minima or a loss depending on the first seed is logically different.

\section{Analytical inputs}
For a reverse word $w=(e_1,\ldots,e_j)$ set
\[
 S_i=\sum_{\ell\le i}e_\ell,\quad t_i=S_i-\lambda i,\quad
 g_i=2^{-t_i},\quad \beta_i=\tfrac13\sum_{\ell=1}^i g_\ell .
\]
Use $S_0=t_0=\beta_0=0$, $g_0=1$. The reverse steps $I_e(y)=(2^e y-1)/3$ are integral exactly when $y\equiv\beta_j\bmod3^j$. This one test also implies all prefix tests. The $i$th ancestor is $z_i=(y-\beta_i)/g_i$. At a positive odd target every integral step produces a positive odd predecessor. We include nonunit leaves in word sums unless specified otherwise.

Under independent gaps of probabilities $2^{-e}$ let $p_j(y)=3^j\PP(\beta_j\equiv y\bmod3^j)$ and $p_0=1$. Thus $p_j(y)$ is the sum of $g_j$ over legal words. Use the estimates
\begin{equation}\label{trit}
 \|p_m-p_\ell\|_{L^1(\Z_3)}\ll_D (\min(m,\ell))^{-D},\qquad
 \eta=\inf_{j\ge1,\ 3\nmid y}p_j(y)>0 .
\end{equation}
The first estimate for $m,\ell\ge1$ is Tao's fine-scale mixing \cite{tao}, or follows by forgetting the clock in joint mixing \cite{joint}. For the second see \cite{envelope,el}. It also follows from the joint central floor \cite{floor}. The appendix of Note I supplies proofs of both inputs from Tao's renewal bound. Haar measure is normalized on all of $\Z_3$. Denote the $L^1$ limit by $\rho$. Its average on any level-$j$ cylinder is $p_j$.

We also use the first-entry theorem of Note I. Write $d_v$ for the logarithmic density of all positive shortcut starts visiting the odd $v$, $K=\tfrac12\log(4/3)$ and $L=K/\eta$. Note I gives $1/v\le Ld_v$ for each nonperiodic odd unit, and Section~\ref{sec:lift} uses its stopped version. For clarity we rederive the needed part of \cite[eq.~(2)]{aggregate}. On $[Y,2Y)$, after deleting $O(Y^{1-\xi})$ targets including the periodic ones, one has
\begin{equation}\label{agg}
 \sum_{y\ {\rm retained}}|K y d_y-h_J(y)|=o(Y),
 \qquad J=\lfloor(\log_2Y)/20\rfloor ,
\end{equation}
where $h_J$ is nonnegative, periodic modulo $3^J$, and its averages over fixed ternary cylinders converge to the averages of $\rho$. We give the derivation for logarithmic densities in Section~\ref{sec:lift}. Here $d_y$ also covers even shortcut targets. We do not apply \eqref{agg} pointwise on a prescribed orbit.

\section{Adaptive precision in the inverse tree}

The next lemma converts a simultaneous lower bound on the displacement $t$ into a bound on the \emph{sum} of all weights. Controlling the largest individual inverse gain would not suffice.

\begin{lemma}\label{adaptive}
Let $N=rn$. Suppose at an odd unit $y$ that for every legal prefix of length $i=(l-1)n+j$, $1\le j\le n$, $1\le l\le r$,
\begin{equation}\label{bar}
 t_i\ge d\min(j,n-j)^\delta-lD
\end{equation}
for constants $d,\delta,D>0$. Then $p_N(y)\ll\exp(O(r))$, with constants depending only on $d,\delta,D$ and \eqref{trit}.

Also, for any prefix-closed family of unit words satisfying $t_i\ge s i$ at all its nonempty prefixes, where $s>0$ is fixed, every finite prefix-free selection has sum of $g_i$ bounded by a constant depending only on $s$ and \eqref{trit}.
\end{lemma}
\begin{proof}
Under \eqref{bar} we have $\beta_i\le C 2^{rD}$ by summing the convergent series of $2^{-d j^\delta}$ and then the geometric series in $l$. In the second case $\beta_i\le C_s$. Denote either bound, increased to at least one, by $B$.

At fixed $i,S_i$ the integer endpoints $z_i$ are distinct and in an interval of length $B2^{t_i}$. For distinctness either follow the unique forward orbit or decode the numerator $2^{S_i}\beta_i$ successively from its powers of two after subtracting $3^{i-1}$. The latter proof applies also to words specified only on ternary cylinders. In particular there are at most $1+B2^t$ prefixes for a given $t=t_i$.

Set $\ell(t)=\max(0,\lfloor t/8\rfloor)$ and value a prefix ending at $z$ by
\[
 2^{-t}p_{\ell(t)}(z).
\]
Start with value one. Compare the sum at the children of any subset of parents of the same depth and total with the sum at those parents. Dropping children can only reduce the increase. For $t\ge16$ use the exact recursion
\[
 p_{\ell(t)}(z)=\sum_{e:\ I_e(z)\ {\rm integral}}\frac3{2^e}
                         p_{\ell(t)-1}(I_e(z)).
\]
The change for a fixed $e$ replaces $p_{\ell(t)-1}$ by $p_{\ell(t+e-\lambda)}$ at the child. For $e\le t$ the larger precision $k$ of these two is at most $t/4$, and the smaller is $\gg t$. In one period $3^{k+1}$ of the \emph{parent} interval the legal parents map bijectively onto the $3^k$ child residues. Since $3^{k+1}\ll2^t$, summing absolute differences over our subset of parents costs $O_A(B2^t t^{-A})$ by \eqref{trit}. After multiplication by $2^{-t}3/2^e$ this gives $O_A(B2^{-e}t^{-A})$.

For $e>t$ use $p_k\le3^k$ and $3^{\ell(t+e-\lambda)}\le2^{(t+e)/5}$. The total added value from those $e$ is $O(B2^{-3t/5})$. This separate estimate avoids an unjustified periodic averaging on a short interval. For $-rD\le t<16$, simply summing child values gives $O(2^{-t}+B)=O_D(B+2^{rD})$. The same bound is constant in the positive linear case.

At each depth the $t$ values are spaced by one. The positive error for $t\ge16$, summed over all totals, is bounded by
\[
 C_A B\left(1+\max(0,d\min(j,n-j)^\delta-rD)\right)^{1-A}.
\]
Summing over $j,l$ costs at most $O_A(B r(1+r)^{1/\delta})$ for $A>1+1/\delta$, by splitting at $d\min(j,n-j)^\delta=2rD+32$. The small-$t$ terms cost at most an additional polynomial in $r$ times $B+2^{rD}$. This bounds the value at any level up to $N$ by $\exp(O(r))$. To include nonunit final leaves use the \emph{preceding} level. Since $p_1$ vanishes on nonunits and is at most two,
\[
 p_N(y)\le \frac{2}{\min(1,\eta)}
 \sum_{|w|=N-1}g_{N-1}p_{\ell(t_{N-1})}(z_{N-1}).
\]
For the positive linear barrier retain selected vertices without expanding them and drop unwanted children. The same estimates now sum $\sum_i(1+si)^{1-A}$, finite for $A>2$. Each selected unit costs at least $\min(1,\eta)g_i$ in the potential. This proves the second assertion.
\end{proof}
\section{A bridge that excludes all large competing gains}

Set $\alpha=1/\lambda$, $p=1-\alpha$, and fix $\delta=1/8$. Choose arbitrarily large $H$ for which $n=\lceil H/\lambda\rceil$ satisfies
\[
 .05<\Delta=\lambda n-H<.10.
\]
Such $H$ exist by irrational rotation. In this section only, give a shortcut parity word independent Bernoulli letters with probability $\alpha$ of a one. Write $X_m=\lambda N_m-m$, where $N_m$ counts ones among its first $m$ letters. Thus the displacement walk is centered. The following construction refines the bounded-gain bridge in \cite[Section 5.4]{bridge}.

We record the flat killed-walk bound used below. Starting at $x\ge0$, the probability of staying nonnegative through $m$ letters and finishing at a prescribed $y\ge0$ is at most
\begin{equation}\label{ballot}
 C(1+x)(1+y)(m+1)^{-3/2}
\end{equation}
for either sign of the centered walk. Here is an elementary justification. The largest atom of the unrestricted sum is $O((m+1)^{-1/2})$ by the binomial estimate. If $P_m(x)$ is the survival probability, stopping the centered walk at first failure or time $m$ bounds the mean surviving height, with the event indicator included, by $x+C$ since the overshoot is bounded. Finishing above $u\sqrt m$ costs at most $(x+C)/(u\sqrt m)$. Finishing below it while surviving costs at most $C(u+m^{-1/2})P_{\lfloor m/2\rfloor}(x)$ by the unrestricted second half. Taking $u$ small and then $m$ large gives $P_m(x)\ll(1+x)/\sqrt{m+1}$ by induction. Use this bound on the first third and the reversed last third from $y$, then the unrestricted atom bound on the independent middle third, to get \eqref{ballot}.

\begin{lemma}\label{bridgelemma}
There is an event $\mathcal G$ of probability $\gg H^{-3/2}$, with $n$ ones, first letters $110$, last letters $10$, and
\begin{align}
 X_H&=\Delta,\qquad X_m>\Delta\quad(0<m<H),\nonumber\\
 X_m&\ge \min(m,H-m)^\delta-C_0,\qquad
 X_{\lfloor H/2\rfloor}\ge c_0\sqrt H . \label{arch}
\end{align}
The constants are absolute. For its inverse word read from the end, let $w_j$ be the forward displacement just before the $j$th reversed one. Then
\[
 w_j\ge \min(j,n-j)^\delta-C_0,\quad
 H_j-\lambda j=w_j-\Delta ,
\]
where $H_j$ is the clock through that reversed one. The class of the final site modulo $3^n$ is $\beta_n$.

Let $\phi(z)=u z+v$ be any fixed affine map on $\Z_3$ with unit slope. Uniformly in $\phi$ and $A\ge0$, conditionally on $\mathcal G$, the probability that at $\phi(\beta_n)$ some legal reverse word of grade $1\le j\le n$ has displacement
\begin{equation}\label{bad}
 t<w_j/4-A
\end{equation}
is at most $C(1+A)p^A$. Grade means number of odd decisions. The competitor may use arbitrary positive exponents.
\end{lemma}

\begin{proof}
Fix the five displayed outer bits, leaving $H-5$ middle bits with $n-3$ ones. The middle displacement is $\Delta+5-3\lambda>0$. Its prescribed count has probability $\gg H^{-1/2}$ by Stirling's formula. Rotate a middle word at a minimum of its partial sums. At least a $1/(H-5)$ fraction of words stay nonnegative relative to the start of that middle part. The first three displacements are $\lambda-1,2\lambda-2,2\lambda-3$, all larger than $\Delta$. The last two letters start at $\Delta+2-\lambda$ and finish at $\Delta$ after an upward step and a downward step. This proves the strict interior condition on a set of probability $\gg H^{-3/2}$.

At position $m$ and height $w\ge0$, the probability of passing through $w$ while staying nonnegative and ending at $\Delta$ is at most
\[
 C\frac{(1+w)^2}{(1+m)^{3/2}(1+H-m)^{3/2}}
\]
by \eqref{ballot} on the two pieces. Possible $w$ have spacing $\lambda$. Summing over violations of the lower envelope, with $l=\min(m,H-m)$, costs at most
\[
 C H^{-3/2}\sum_{l\ge C_0^{1/\delta}}(1+l)^{3\delta-3/2}.
\]
This is arbitrarily small relative to $H^{-3/2}$ for large $C_0$. The analogous cost of a low midpoint is $O((c_0+H^{-1/2})^3 H^{-3/2})$. Fix $C_0$ large and $c_0$ small. This proves the claim about $\mathcal G$.

For a suffix starting at position $m$ just before its first one, $H_j=H-m$ and $w_j=X_m=\lambda(n-j)-m$. We have $m\ge n-j$, $H-m\ge j$. These observations give the asserted displacement bounds. In particular each active suffix has
\begin{equation}\label{betabound}
 0<\beta_j=\tfrac13\sum_{i=1}^j 2^{\Delta-w_i}\le C
\end{equation}
uniformly. Here the active word means the particular word sampled from $\mathcal G$.

To prove the competing-word assertion give the reverse shortcut bits of a competitor the same Bernoulli probabilities, ending at the $j$th one. The competitor displacement $t=H'-\lambda j$ for clock $H'$ is a centered walk of the opposite sign. We use this walk only for counting. If any prefix drops strictly below $-A$, count the first such crossing. It occurs at a one, with $-A-(\lambda-1)\le t<-A$. For fixed $j,H'$ the sum of competitor probabilities is at most
\[
 C(1+A)(1+j)^{-3/2},
\]
by applying \eqref{ballot} to the preceding $H'-1$ bits started at $A$. Otherwise count all competitors that stay above or at $-A$ and satisfy \eqref{bad}. For these the bound at fixed $j,H'$ is
\[
 C(1+A)(1+A+t)(1+j)^{-3/2}
\]
by \eqref{ballot}. A first crossing always satisfies \eqref{bad} since $w_j\ge0$.

Fix also the active cut $m$ and put $w=\lambda(n-j)-m$. Each competitor specifies one residue of the active $\beta_j\bmod 3^j$, because $\phi$ is bijective and $\beta_n\equiv\beta_j\bmod3^j$. By \eqref{betabound}, at most
$1+C2^{H-m}/3^j\ll 2^w$ active suffixes qualify. Indeed $2^{H-m}\beta_j$ is an integer, its residue is prescribed, and distinct gap words of a fixed total have distinct numerators by the decoding in Lemma~\ref{adaptive}. Only suffixes satisfying the offset bound are counted.

The probability of each active suffix divided by the competitor probability is
$p^{H-m-H'}=p^{w-\Delta-t}$. The active prefix through the first $m$ letters has probability at most $C(1+w)(1+m)^{-3/2}$ by \eqref{ballot}. For $-A\le t<w/4-A$ the sum of $(1+A+t)p^{-t}$ is at most $C(1+w)p^{A-w/4}$ by geometric summation. First crossings satisfy the same estimate with the height factor omitted. Multiplying gives, before conditioning, a bound at $j,m$ of
\[
 C(1+A)p^A
 \frac{(1+w)^2(2p^{3/4})^w}{(1+j)^{3/2}(1+m)^{3/2}}.
\]
Here $2p^{3/4}<1$. Summing first over $0\le m\le\lambda(n-j)$ gives a factor $O((1+n-j)^{-3/2})$ in place of the $w,m$ factors, by splitting the range in half. Summing over $j$ then costs $O(n^{-3/2})$. Division by $\PP(\mathcal G)$ finishes the proof.
\end{proof}

\section{Compatibility through arbitrarily many blocks}

Choose the terminal block first and add blocks backwards. Suppose $i$ terminal blocks have been chosen. Their composite is
\[
 C=B_*+3^{in}2^{-iH}Y ,
\]
where $Y$ is the next boundary to be specified. We require that every compatible prefix, ending at position $j$ in reverse block $l$, satisfy
\begin{equation}\label{inv}
 t_{(l-1)n+j}\ge \tfrac14\min(j,n-j)^\delta-lD .
\end{equation}
Here $D$ is a sufficiently large absolute constant. This condition through $i$ blocks depends only on $C\bmod 3^{in}$ and so will be preserved.

For any rival prefix through these $i$ blocks let $S',B'$ be its clock and offset, $t_0'=S'-\lambda in$. By \eqref{inv}, $t_0'\ge-iD$, $0\le B'\le C_1 2^{iD}$, with $C_1$ independent of $D\ge1$. At fixed $t_0'$ there are at most $1+C_1 2^{iD+t_0'}$ rivals by the numerator count. Include the empty prefix when $i=0$. At the rival cut the ancestor is
\[
 Z=2^{S'}(B_*-B')/3^{in}+2^{S'-iH}Y=\phi(Y).
\]
This is a fixed affine bijection of $\Z_3$ since the two offsets agree modulo $3^{in}$. The map is fixed \emph{before} the next choice of a block.

Sample that block under $\mathcal G$, specifying $Y\equiv\beta_n\bmod3^n$. Apply Lemma~\ref{bridgelemma} with
\[
 v=t_0'+iD\ge0,\qquad A=v+D-C_0/4.
\]
Outside the exceptional event every continuation through $j$ more odd steps has
\[
 t_0'+t\ge w_j/4-(i+1)D+C_0/4
             \ge\tfrac14\min(j,n-j)^\delta-(i+1)D.
\]
The union bound over all prefixes is at most
\[
 C\sum_{v\ge0}(1+C_1 2^v)(1+v+D)p^{v+D-C_0/4}
 \ll (1+D)p^D ,
\]
where $v$ runs over a translate of the integers. We used $2p<1$. Taking $D$ large makes this less than one uniformly in $i,H$. Thus one can add the next block. No independence of rival events, or of different blocks after selection, is assumed.

It follows by induction that for every $r$ a single compatible class modulo $3^{rn}$ satisfies \eqref{inv}. For any positive odd integer $C$ in the class, Lemma~\ref{adaptive} gives
\begin{equation}\label{mass}
 p_{rn}(C)\le C_2\exp(C_3 r).
\end{equation}
The count here includes all histories through the specified number of odd steps. To pass beyond this depth we next choose the higher digits of a positive integer.

\section{Positive integer lifts and unrestricted depth}\label{sec:lift}

\paragraph{The prescribed links.}
Specify the full forward shortcut parity string and a final odd letter by a single congruence on the start modulo $2^{rH+1}$. Require also a fixed nonzero residue modulo three. The final values $C$ then run through a tail of one progression modulo $2\cdot3^{rn+1}$, since the slope is $3^{rn}2^{-rH}$. This progression is contained in the chosen ternary cylinder. The odd sites after the initial one are all units. For each fixed string, all sites are distinct for sufficiently large starts, since the affine slopes at distinct times are distinct.

In each block the forward ratios tend to $2^{X_m}$ as the start increases. Hence $b<c$ and all interior sites exceed $c$. The peak among odd sites is at least a constant times $b\,2^{c_0\sqrt H}$, since after the most recent odd departure a single increase of factor at most two is followed only by halvings until the next odd site. The lower envelope in \eqref{arch} shows that $Q$ is bounded by an absolute constant by summing $2^{-X_m}$ over departure times. The initial $110$ must be followed by a one, since otherwise $X_4=2\lambda-4<0$. Thus the first two exponents are $1,2$, giving $b\equiv11\bmod16$. The final exponent is two, hence $c\equiv1\bmod3$. The suffix bound \eqref{betabound} gives $q=1+\beta_n-2^\Delta\le1+C'$ with an absolute $C'$. The shifted recursion
$2^e(x'+1)=3(x+1)+2^e-2$ gives $q\ge1/2$ from the last step alone.

\paragraph{A small arithmetic check.}
With $H=11,n=7$ the shortcut bits $11011101010$ and a final odd letter give the example
\[
 859,\ 1289,\ 967,\ 1451,\ 2177,\ 1633,\ 1225,\ 919
\]
on odd sites. Here $2^{11}c-3^7 b=3479$ and $q=835/512$. This illustrates the endpoint and clock conventions only. The asymptotic peak and splitting estimates use sufficiently large $H$.

\paragraph{The splitting cost.}
Let $P$ be the index of the odd peak and $T_P$ the division total before it. Move the first exponent one into the homogeneous part and put
\[
 F'=\frac{2^H(c+1)-3^n(b+1)}2,\quad
 h=2^{T_P-1},\quad k=3^{n-P},\quad
 G=\frac{F'}{hk}=qR\prod_{i=P}^{n-1}\left(1+\frac1{3x_i}\right).
\]
The product identity follows from the unshifted recursion on the suffix. Thus $G\ge qR$, and $G\le 2qR$ for large starts by the bound on $Q$. For large $H$ we have $G\ge12$ and $T_P\ge3$ by the growing peak ratio, so $4\mid h$. The endpoint congruences give $v_2(F')=1$ and $3\nmid F'$. Choose positive integers with
\[
 F'=kL'+hD',\quad
 L'/h,\ D'/k\in[G/4,3G/4],\qquad D'\text{ odd},\quad 3\nmid L'.
\]
Indeed a solution exists by coprimality, and translating it by $(h,-k)$ permits a class of translations modulo six within three of the normalized midpoint. Then $v_2(L')=1$ and $3\nmid D'$. Write $D'=z+(D'-z)$ with $z=2$ or $4$ so that $D'-z$ is prime to six. Here $D'\ge9$, since $k\ge3$ and $G\ge12$. Removing factors two and three from each of the three coordinates $L',z,D'-z$ leaves the normalized product
\[
 \Lambda=\frac{(L'/2)(D'-z)}{2^{H-1}}
 \ \ge\ \frac{3}{160}qG\ \ge\ \frac{3}{160}q^2 R ,
\]
since $D'-z\ge D'/5$ and $L'D'/F'\ge 3G/16$. The inequality $L'D'/F'\le G/4$ gives $\Lambda\le qG/8$. Thus the same obstruction applies to $\log(1+\Lambda)$ and any larger cost. The coordinate with coefficient $z$ contributes no prime outside two and three, even with the powers from adjacent links included.

\paragraph{Averaging over ordinary targets.}
Here is a proof of the part of \cite[eq.~(2)]{aggregate} used in this argument. It uses the sharp level limit from Note I instead of a natural-density input. Let $T$ denote the shortcut map, $\mathsf P$ its action on masses by pushforward, $a(x)=1/x$ and $F_j=\mathsf P^j a$. Put $I=[1,2Y]\cap\N$, $J=\lfloor(\log_2Y)/20\rfloor$, $B=T^J(I)$. Retain $y\in[Y,2Y)$ if no point of $I$ reaches $y$ after $J$ or more steps. This removes all periodic targets. At most $(J+1)|B|$ targets are removed. They are reached from $B$, and $T^J y\in B$ because $y\in I$. For one outside $B$, the last point in $B$ before it and the distance to the next point in $B$ determine it. Each orbit visits at most $J$ retained targets, counting multiplicities.

The parity bijection and the binomial tail show that only $O(Y e^{-c' J})$ sources in $I$ use more than $.6J$ odd letters. The other outputs are at most $2Y(3^{.6}/2)^J+(3/2)^J$. Thus $(J+1)|B|\ll Y^{1-\xi}$ for some $\xi>0$.

For a retained $y$, $F_j(y)$ counts first arrivals with harmonic weights, so $F_j(y)\to Kd_y$ by Note I. Telescope the differences $\mathsf P^j v$ for $j\ge J$, where
\[
 v(x)=(\mathsf P a-a)(x)=\frac{3\1_{x\equiv2\bmod3}-1}{2x}+O(x^{-2}).
\]
Only $x>2Y$ contribute. Partition those sources into log intervals $[A,2A)$, starting at $A=\log(2Y+1)$ and doubling $A$ successively (take integral $Y$). Write $v_A$ for the restriction to one such shell and $t=\lfloor A/64\rfloor$. The shell transport estimate in the proof of \cite[Lemma 2.2]{long}, projected onto the endpoint and applied to the centered trit weight $(3\1_{x\equiv2\bmod3}-1)/2$, gives $\|\mathsf P^t v_A\|_1\ll_D A^{-D}$. The $O(x^{-2})$ remainder has total mass $O(e^{-A})$. If $J\le j<t$, then $T^j x\ge e^A2^{-t}>2Y$ for large $Y$, since $A\ge64t>64J$. Hence
\[
 \sum_{j\ge J}\sum_{y\ {\rm retained}}|(\mathsf P^j v_A)(y)|
 \le J\|\mathsf P^t v_A\|_1
\]
by the visit count applied to the absolute measure after time $t$. Summing over the doubling values of $A$ gives $\sum_{y\ {\rm retained}}|Kd_y-F_J(y)|=o(1)$. Each finite layer only sees finitely many source integers, so telescoping and the absolute estimate justify passage to the limit.

For any word of length $J$ with $p$ odd departures, the inverse is positive and integral at these heights exactly on its ternary class modulo $3^p$. As in Note I the offset is at most $(3/2)^J$. Hence
\[
 yF_J(y)=(1+O((3/2)^J/Y))h_J(y),\qquad
 h_J(y)=\sum_{\rm words}\frac{3^p}{2^J}\1_{\rm legal}(y).
\]
The nonnegative function $h_J$ has average one per period $3^J=o(Y)$, proving \eqref{agg}. Its average on any fixed class modulo $3^m$ tends to $p_m$ on that class. Indeed read a uniform parity word backwards and couple to infinitely many independent fair bits. As soon as $m$ ones occur the class is fixed by their first $m$ geometric gaps. Failure to see them has probability tending to zero for fixed $m$. This also proves the stated cylinder convergence.

\paragraph{Choosing a lift.}
Fix $H,r$ first and then let $Y\to\infty$. The progression for $C$ occupies a fixed fraction $1/(2\cdot3^{rn+1})$ of the interval. Its $h_J$ average tends to the value of $p_{rn+1}$ on its cylinder, since along odd integers every ternary period is traversed and $3^J=o(Y)$. By nonnegativity and the cylinder average identity this value is at most $3p_{rn}$. Deleting the exceptional targets costs a vanishing proportion of the progression. Equation~\eqref{agg} and \eqref{mass} therefore yield arbitrarily large nonperiodic lifts with
\[
 C d_C\ll\exp(O(r)).
\]
No quantitative uniformity of the required starting size in $H,r$ is claimed.

\paragraph{Passing to all depths.}
For a nonperiodic $C$ the nonperiodic case of the disjoint-event argument of Note I gives
\begin{equation}\label{full}
 \mathcal W(C)\le (63/5)L C d_C.
\end{equation}
Here are the details for the changed stopping rule. For each selected $v$ let $b=m_C(v)$, and count sources reaching $C$ whose minimum through $C$ is $b$ and which visit $v$ by their first visit to $b$. These events are disjoint by the antichain condition. If no odd unit below $b$ reaches $v$, the event contains the visitors to $v$ up to a null set. An earlier $b$ or $C$ would give a repetition and make $C$ periodic. The only possible odd multiple of three below $b$ is an initial odd part, an exception with logarithmic density zero. The lower logarithmic density is consequently at least $1/(Lv)$.

Otherwise choose a last low unit $h<b$ at maximal distance before $v$ on such a path. Its unit siblings $z_s=4^s h+(4^s-1)/3$, $s\ge1$, have the same successor and exceed $b$ since $U(h)\ge b$. None has a low unit ancestor by maximality. Their visiting sets are disjoint and contained in the event up to the same null exceptions. Their lower bound in sum is at least $5/(63L(h+1/3))\ge5/(63Lv)$, by taking finite subsums as in Note I. This proves \eqref{full} since $b\le C$ in every summand. Together these estimates prove Theorem~\ref{th:counter}.

The different links' incoming side branches can also be taken together. For a link $b\to c$ they consist of visitors to $c$ that do not visit $b$. Different such regions are disjoint, by nesting of visiting sets. Within each region stop at the minimum through $c$. Stopping through $C$ gives the same minimum and path because all later states up to $C$ exceed $c$. Thus selections from different regions remain incomparable and their \emph{sum} is bounded by \eqref{full}.

\section{A single infinite forward word}\label{sec:forward}

The construction admits a stronger order of quantifiers. Write $\theta_*=H_2(1/\lambda)$ for binary entropy in bits. Fix any infinite list of sufficiently large admissible lengths $H_1,H_2,\ldots$ from Section 4. Put $L_i=\sum_{j\le i}H_j$, $n_i=\lceil H_i/\lambda\rceil$, $N_i=\sum_{j\le i}n_j$.

\begin{corollary}\label{cor:forward}
One can choose a \emph{single} infinite forward shortcut parity word made of these blocks. For every finite prefix of $r$ complete blocks, arbitrarily large positive odd integer starts realize that prefix with all the link properties of Theorem~\ref{th:counter}. On the same realization, \emph{all} $r$ terminal sites $C_i$ are nonperiodic and satisfy
\[
 \mathcal W(C_i)\le C'\exp(C'' i)\qquad(1\le i\le r)
\]
with absolute constants. In particular take $H_i\ge\exp(i^2)$ to make the ratio of total capacity at the last site to accumulated splitting cost tend to zero.

If $H_i\to\infty$, one can also require that the least positive integer $a_i$ realizing the first $L_i$ parity bits satisfy
\[
 \liminf_{i\to\infty}\frac{\log_2 a_i}{L_i}\ge\theta_* .
\]
Thus even full compatibility of these parity prefixes and the availability of the indicated lifts do not imply that an ordinary positive integer realizes the whole word.
\end{corollary}
\begin{proof}
Choose forward blocks independently from their respective conditional laws given $\mathcal G$. For the moment fix an endpoint $r$ and inspect the first $r$ blocks in reverse order. Starting with $B_0=0$, replace the term $lD$ in \eqref{inv} by a cumulative integer allowance $B_l$, increasing by at least one each block. In the $l$th reverse block use its own length $n_{r-l+1}$. Having inspected $l-1$ blocks, take the least integer increment $D_l\ge1$ that makes the new inequalities hold. Such an increment exists, since even the smallest possible clock at a given depth is at least that depth.

Uniformly in the inspected blocks, the calculation of Section 5 gives, for each sufficiently large integer $d$,
\[
 \PP(D_l>d\mid\text{inspected blocks})\le C(1+d)p^d.
\]
For clarity, in that calculation replace $iD$ by $B_{l-1}$ and the next $D$ by $d$. The offset bound still holds because $\sum_{h<l}2^{B_h}\ll2^{B_{l-1}}$. All earlier clocks and depths are replaced by the corresponding sums of their actual block lengths. The affine slope at the cut remains a power of two and all constants are uniform. The next block is independent of the inspected ones.

For some fixed $\sigma>0$, the conditional expectation of $\exp(\sigma D_l)$ is therefore at most an absolute $M_0$. Iterating expectations gives
\[
 \PP(B_r>A r)\le (M_0 e^{-\sigma A})^r .
\]
Choose $A$ large enough that the sum of these bounds over $r\ge1$ is less than one. The allowances used for different endpoints may differ. With positive probability the chosen forward sequence works for all endpoints simultaneously.

On this event $p_{N_i}(C_i)\le \exp(O(i))$ on the corresponding cylinder for each $i$. Indeed the proof of Lemma~\ref{adaptive} works verbatim with common loss $Ai$ and $i$ different lengths. The offset bound is now $O(i 2^{Ai})$, and the summation over each block uses only the distance to its nearer end, independent of its length.

Fix $r$ again and lift the whole prefix, including a final odd letter and initial nonzero trit. The starts in a long interval $[Y,2Y)$ run through one progression of step $2^{L_r+1}\cdot3$. At cut $i$ their images run through one progression of step
\[
 2^{L_r-L_i+1}3^{N_i+1}.
\]
Its ternary part is fixed to precision $N_i+1$, and the binary factor is coprime to three. The image interval is a fixed dilation of $[Y,2Y)$ up to a bounded translation, with all parameters held fixed as $Y\to\infty$. Thus the exceptional proportion is $o(1)$ at each cut. The average over all chosen starts of $C_i d_{C_i}\1_{\{C_i\ {\rm retained}\}}$ is at most $(3p_{N_i}(C_i)+o(1))/K$ by \eqref{agg} and the cylinder average calculation. This is $O(\exp(O(i)))$ with absolute constants after $Y$ is sufficiently large. Markov's inequality with additional factors $2^{i+2}$ and a union bound leave a positive fraction of starts that satisfy all the desired bounds by \eqref{full}. The sum of the exceptional proportions vanishes for each fixed $r$. This proves simultaneous lifting.

Finally the conditional law within each block is uniform on its allowed words, since the number of ones is fixed. By Lemma~\ref{bridgelemma} each such word has conditional probability at most $C H_j^{3/2}2^{-\theta_* H_j}$. If $H_j\to\infty$, the largest probability of any prefix through $i$ is at most $2^{-\theta_* L_i+o(L_i)}$. At most $2^{(\theta_*-\varepsilon)L_i}$ words can be supplied by starts below that number. The probability of this small-start event is summable in $i$ for each fixed $\varepsilon>0$. Apply Borel--Cantelli for a countable sequence $\varepsilon\downarrow0$. The resulting probability-one event intersects the positive-probability event above.
\end{proof}

Each finite parity word determines one class of starts modulo $2^{L_i}$, so the nested classes specify a single $2$-adic integer. The last assertion gives an exponential lower bound on the least realizing seed for this choice. With $H_i\ge\exp(i^2)$, the sum of all the $\mathcal W(C_i)$ on the simultaneous lifts is still only $\exp(O(r))$, whereas the last link alone costs $\gg\exp(r^2/2)$. No information about the orbit past the final cut was imposed.

\section{Where the global capacity can accumulate}

Return to the actual infinite-time minimum $m(v)$ and the stopped forest of Note I. Thus $P(X)$ uses only endpoints at most $X$, and $R_0(X)$ counts odd unit roots at most $X$. For each odd unit $z$ let $b=m(z)$ and write its path to the first minimum in reverse order as
\[
 b=z_0,z_1,\ldots,z_j=z,\qquad u_i=\log_2(z_i/b).
\]
Fix $s=.01$ and $D_0=60$. Say that $z$ is a slow record if $j\ge1$ and
\begin{equation}\label{slow}
 sj-u_j\ge s i-u_i\quad(0\le i\le j),\qquad
 u_j\le D_0\log_2(1+j).
\end{equation}

\begin{theorem}\label{th:slow}
With an absolute implied constant,
\[
 \boxed{P(X)\ll R_0(X)+
             \sum_{\substack{z\le X\\z\ {\rm slow\ record}}}m(z)/z .}
\]
The estimate uses only \eqref{trit} among the analytical inputs.
\end{theorem}
\begin{proof}
For each selected endpoint $v$ take the index maximizing $si-u_i$ along its path, breaking ties by choosing the first such index. Denote the corresponding vertex by $z$ and its index by $j$. It is a record in the first sense of \eqref{slow}. Every further inverse prefix of length $l$ along the path has actual site $w_l\ge z 2^{sl}$, so $z\le v$. Denote its relative inverse weight by $g_l$ using the gaps after $z$. By the exact product formula
\[
 \frac z{w_l}=g_l\prod_{a=1}^l(1+1/(3w_a)).
\]
Thus $t_l\ge sl$ on all these prefixes, and the product is bounded by a constant depending only on $s$. The paths assigned to the same $z$ give a prefix-free selection. By Lemma~\ref{adaptive}, their total cost is $O(b/z)$. A choice of the empty suffix causes no problem. This pays for roots and slow records.

For the remaining records we prove summability per root. First, along any path to a first minimum the sum of reciprocal sites is bounded by an absolute constant. See also \cite[Lemma 1]{val} and \cite[Distinct images]{plasma}. Here is a short proof. All shortcut sites up to and including that minimum are distinct, since a repetition beforehand forces the minimum to have occurred earlier. Among sites in $[2^a,2^{a+1})$, omit at most $a$ within $a$ shortcut steps of the end. The parity bijection gives $O(2^a e^{-c'a})$ sites with more than $.6a$ odd steps in the next $a$. All other images after $a$ steps are distinct and at most $2(3^{.6})^a+(3/2)^a$. Dividing the count by $2^a$ and summing over $a$ proves the assertion.

In particular the displacement $t_i$ from the root satisfies $0\le t_i-u_i\ll1$ by the same product formula. Also $\beta_j\le j/3$ since $t_i\ge0$. For fixed $j$ and $k=\lfloor t_j\rfloor$ there is at most one total $S_j$. Possible endpoints
$z=2^{t_j}(b-\beta_j)$ lie in an interval of length $O(j2^k)$.

The record condition implies that the first $l$ forward odd steps from $z$ have total clock at most $(\lambda+s)l+O(1)$ for each $l\le j$. Indeed their displacement is $t_j-t_{j-l}\le u_j-u_{j-l}+O(1)\le sl+O(1)$. Since $k\le S_j$, the first $k$ shortcut letters contain at least $(k-O(1))/(\lambda+s)$ ones. To see this, take $l$ to be the number of such ones. The clock through the full $l$ gaps is at least $k$. By the parity bijection there are $O(2^{\theta k})$ admissible sites per block of $2^k$ integers, where
\[
 \theta=H_2(1/(\lambda+s))<.954,\qquad
 H_2(x)=-x\log_2x-(1-x)\log_2(1-x).
\]
This follows from the binomial tail bound, with a bounded shift in the threshold. Each site has weight $O(2^{-k})$. Therefore the omitted records cost, per root, at most
\[
 C\sum_{j\ge1}(1+j)
       \sum_{k\ge D_0\log_2(1+j)-1}2^{-(1-\theta)k}<\infty ,
\]
as $D_0(1-\theta)>2$. This proves the claim.
\end{proof}

\section{What remains for escape}
Theorem~\ref{th:slow} controls endpoints that approach the minimum rapidly, even with unbounded inverse depth and arbitrarily high intermediate sites. The remaining sum may count nested records more than once. Neither it nor the number of roots has been proved sublogarithmic. Note I supplies a complementary bound in terms of a moment of disjoint minimum events. One can combine them separately at each root. If $S_b(X)$ is the sum in the theorem restricted to minimum $b$, for some absolute $C$ we have
\[
 P(X)\le R_0(X)+\sum_{\substack{b\le X\\b\ {\rm root}}}\min\{L b u_b,\ C(1+S_b(X))\}.
\]
Indeed the last-low-site injection in Note I pays for all contaminated or periodic selections by $R_0(X)$. On each remaining group apply both the clean visiting-set bound of Note I and the argument of Theorem~\ref{th:slow}.

\paragraph{The seed restriction.}
The simultaneous lifts have large starting heights chosen after fixing the desired prefix. They contradict a uniform bound charging the logarithmic splitting costs to the corresponding stopped incoming trees alone. They give no counterexample to an estimate for a single fixed start, or to an estimate using later forward behavior. Proving such a restriction on a putative escaping orbit remains essential for this approach. Corollary~\ref{cor:forward} quantifies this obstruction even when the forward parity data are nested.

\paragraph{A sufficient target.}
Write $u_b$ for the logarithmic density of starts of genuine minimum $b$ as in Note I. A bound
\[
 \liminf_{X\to\infty}\frac1{\log X}
   \sum_{\substack{b\le X\\ b\ {\rm odd\ unit}}} b\,u_b=0
\]
would exclude all divergent orbits. In fact a divergent orbit supplies distinct roots with $b_{\rm next}+1\le (3/2)(b+1)$, forcing $P(X)\ge \log_{3/2}X-O(1)$. The upper bound of Note I then contradicts the displayed condition. This criterion requires control of the tail of the genuine minimum distribution. No application of the ordinary-target average in Section 6 to the successive minima of a single orbit is justified.

\section*{Acknowledgment of AI assistance}
The author directed the investigation. OpenAI's ChatGPT developed the arguments, prepared this manuscript and assisted with the checks.

\end{document}